\documentclass[11pt]{article}
\usepackage{libertine}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{array}
\usepackage[margin=1in]{geometry}
\usepackage{xurl}
\usepackage[hidelinks]{hyperref}
\usepackage{microtype}
\hypersetup{pdftitle={Monotonicity of the trace ratio numerator across dimensions},
  pdfauthor={Responsible person: Yufeng Liu}}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\T}{^{\mathsf T}}
\newcommand{\St}{\mathcal S}
\newcommand{\R}{\mathbb R}
\newcommand{\lean}[1]{\texttt{#1}}

\title{Monotonicity of the trace ratio numerator across dimensions}
\author{Responsible person: Yufeng Liu\\Hokkaido University\\ORCID 0009-0006-8032-7848\\{\small(Primarily AI-generated text; no human author claimed)}}
\date{5 January 2027}

\begin{document}
\maketitle

\begin{abstract}
Let $B$ be a symmetric positive semidefinite and $W$ a symmetric positive definite $p\times p$ matrix, and let $V_k$ maximize the trace ratio $\tr(V\T B V)/\tr(V\T W V)$ over $p\times k$ matrices with orthonormal columns. Ferrandi, Kravchenko, Hochstenbach, and Oliveira conjectured that the numerator $\tr(V_k\T B V_k)$ is nondecreasing in $k$. We prove that whenever the optimal ratio drops strictly from $k$ to $k+1$, every pair of maximizers satisfies $\tr(V_k\T B V_k)\le \tr(V_{k+1}\T B V_{k+1})$, strictly if $B$ is positive definite, and $\tr(V_k\T W V_k)< \tr(V_{k+1}\T W V_{k+1})$. Uniqueness of the optimal $k$-dimensional subspace forces such a drop. When the ratio stays constant, an arbitrary pair may violate monotonicity, but every maximizer $V_k$ still has a successor $V_{k+1}$ along which the numerator does not decrease and the denominator increases. Hence a monotone choice of maximizers over all dimensions $1,\dots,p$ exists without any uniqueness assumption. The proof compares the maximizers with a trial matrix that extends $V_k$ by one column. All three theorems are formally verified in Lean~4.
\end{abstract}

\section{Introduction}

Let $B,W\in\R^{p\times p}$ be symmetric, with $W$ positive definite, and for $1\le k\le p$ let
\[
\St_k=\{V\in\R^{p\times k}: V\T V=I_k\}.
\]
The trace ratio problem, a standard formulation of linear dimensionality reduction~\cite{ngo2012}, asks for a maximizer of
\[
\rho(V)=\frac{\tr(V\T B V)}{\tr(V\T W V)},\qquad V\in\St_k.
\]
The set $\St_k$ is compact and $\rho$ is continuous on it, so maximizers exist. We write $\rho_k=\max_{\St_k}\rho$ and call $V_k\in\St_k$ a \emph{maximizer} if $\rho(V_k)=\rho_k$. Both traces depend on $V$ only through the orthogonal projector $VV\T$, since $\tr(V\T A V)=\tr(AVV\T)$. We say that the optimal subspace is \emph{unique at dimension $k$} if all maximizers in $\St_k$ have the same projector.

In Fisher's discriminant analysis the solutions for successive $k$ are nested. Trace ratio solutions generally are not, so the behaviour of the numerator and the denominator as functions of $k$ is not immediate. Ferrandi, Kravchenko, Hochstenbach, and Oliveira~\cite[Section~2.4]{fkho} proved that $\rho_k$ is nonincreasing in $k$ \cite[Proposition~7]{fkho}, a fact later used in~\cite{fho}, and, based on experiments, proposed the following.

\begin{quote}
\textbf{Conjecture 8 of~\cite{fkho}.} \emph{Let $B$ be symmetric positive semidefinite and $W$ be SPD, and let $V_{\mathrm{TR}}^{(k)}$ be the quantity determined by the trace ratio method. The quantity $\tr((V_{\mathrm{TR}}^{(k)})\T B V_{\mathrm{TR}}^{(k)})$ is a non-decreasing function of $k$.}
\end{quote}

Corollary~9 of~\cite{fkho} deduces from it that the denominator is nondecreasing as well. The conjecture reappears as Conjecture~5.8 in Ferrandi's thesis~\cite{ferrandi2024}.

The original statement does not address non-unique maximizers. The formalization in Google DeepMind's \texttt{formal-papers}~\cite{fp,fp2022} observed that for $B=2W$ an arbitrary pair of maximizers can have decreasing numerator (Example~\ref{ex:cex} below), and stated the conjecture as an open proposition under uniqueness at both $k$ and $k+1$.

We settle the question for all $B\succeq 0$ and $W\succ 0$. Throughout, $1\le k$ and $k+1\le p$ whenever two consecutive dimensions are compared.

\begin{theorem}\label{thm:lt}
Let $B\succeq 0$ and $W\succ 0$, and suppose $\rho_{k+1}<\rho_k$. Then for all maximizers $V_k\in\St_k$ and $V_{k+1}\in\St_{k+1}$,
\[
\tr(V_k\T B V_k)\le \tr(V_{k+1}\T B V_{k+1}),\qquad \tr(V_k\T W V_k)< \tr(V_{k+1}\T W V_{k+1}).
\]
If $B\succ 0$, the first inequality is also strict.
\end{theorem}

\begin{theorem}\label{thm:uniq}
Let $B$ be symmetric and $W\succ 0$. If the optimal subspace is unique at dimension $k$, then $\rho_{k+1}<\rho_k$. Consequently, if moreover $B\succeq 0$, the conclusions of Theorem~\ref{thm:lt} hold. In particular, Conjecture~8 and Corollary~9 of~\cite{fkho} hold in the form stated in~\cite{fp}, with a strict increase of the denominator.
\end{theorem}

\begin{theorem}\label{thm:sel}
Let $B\succeq 0$ and $W\succ 0$. For every maximizer $V_k\in\St_k$ there is a maximizer $V_{k+1}\in\St_{k+1}$ with
\[
\tr(V_k\T B V_k)\le \tr(V_{k+1}\T B V_{k+1}),\qquad \tr(V_k\T W V_k)< \tr(V_{k+1}\T W V_{k+1}).
\]
Consequently, for $p\ge 1$ there exist maximizers $V_1,\dots,V_p$ along which both the numerator and the denominator are nondecreasing.
\end{theorem}

Thus the only obstruction to the literal reading of the conjecture is the case $\rho_{k+1}=\rho_k$, and there monotonicity holds for a suitable choice of maximizers. Uniqueness at dimension $k+1$ is never needed.

\section{Preliminaries}

For any $V\in\St_m$, $m\ge 1$, and $t\in\R$ we have the identity
\begin{equation}\label{eq:id}
\tr\bigl(V\T(B-tW)V\bigr)=(\rho(V)-t)\,\tr(V\T W V).
\end{equation}
Since the last factor is positive, the left-hand side has the sign of $\rho(V)-t$. In particular, for $t=\rho_m$ it is nonpositive for all $V\in\St_m$, and it vanishes exactly at the maximizers.

Fix $k$ with $1\le k\le p-1$ and put $H=B-\rho_k W$. Let $\lambda_1\ge\dots\ge\lambda_p$ be the eigenvalues of $H$, with orthonormal eigenvectors $q_1,\dots,q_p$, and write $c=\lambda_{k+1}$.

\begin{lemma}\label{lem:fan}
Let $B$ be symmetric and $W\succ 0$. Then $\lambda_1+\dots+\lambda_k=0$, $c\le 0$, and $\tr(U\T H U)\le (m-k)c$ for every $U\in\St_m$ and every $m$.
\end{lemma}

\begin{proof}
For $U\in\St_m$ put $\omega_i=\|U\T q_i\|^2$. Then $\tr(U\T H U)=\sum_i\lambda_i\omega_i$, $0\le\omega_i\le 1$, and $\sum_i\omega_i=m$. Bounding $(\lambda_i-c)\omega_i$ by $\lambda_i-c$ for $i\le k$ and by $0$ for $i>k$ gives
\[
\tr(U\T H U)\le \sum_{i\le k}\lambda_i+(m-k)c .
\]
Taking $m=k$ and $U$ a maximizer shows $\sum_{i\le k}\lambda_i\ge 0$. Taking $U=[q_1,\dots,q_k]$ and using~\eqref{eq:id} shows the reverse inequality. This proves the first and third claims. Finally $kc\le\sum_{i\le k}\lambda_i=0$, so $c\le 0$.
\end{proof}

The bound in Lemma~\ref{lem:fan} is a form of Ky Fan's maximum principle. For $m=k+1$ it reads $\tr(U\T H U)\le c\le 0$, which by~\eqref{eq:id} recovers $\rho_{k+1}\le\rho_k$ \cite[Proposition~7]{fkho}.

\begin{lemma}\label{lem:dir}
For every $V\in\St_k$ there is a unit vector $x$ with $V\T x=0$ and $x\T H x\ge c$.
\end{lemma}

\begin{proof}
The $(k+1)$-dimensional span of $q_1,\dots,q_{k+1}$ contains a unit vector $x=\sum_{i\le k+1}y_iq_i$ orthogonal to the $k$ columns of $V$. Then $x\T H x=\sum_{i\le k+1}\lambda_i y_i^2\ge c$.
\end{proof}

\section{Proofs}

\begin{proof}[Proof of Theorem~\ref{thm:lt}]
Write $\rho=\rho_k$, $\rho'=\rho_{k+1}$, $\delta=\rho-\rho'>0$, and
\[
n_1=\tr(V_k\T B V_k),\quad w_1=\tr(V_k\T W V_k),\quad n_2=\tr(V_{k+1}\T B V_{k+1}),\quad w_2=\tr(V_{k+1}\T W V_{k+1}),
\]
so that $n_1=\rho w_1$, $n_2=\rho' w_2$, and $\rho'\ge 0$. Choose $x$ for $V=V_k$ by Lemma~\ref{lem:dir} and put
\[
b=x\T B x\ge 0,\qquad \mu=x\T W x>0,\qquad \gamma=x\T H x=b-\rho\mu .
\]
The trial matrix $U=[V_k\ \ x]$ lies in $\St_{k+1}$.

First, apply Lemma~\ref{lem:fan} to $V_{k+1}$. By~\eqref{eq:id} and Lemma~\ref{lem:dir},
\begin{equation}\label{eq:a}
-\delta w_2=\tr(V_{k+1}\T H V_{k+1})\le c\le\gamma .
\end{equation}
Second, $\rho(U)\le\rho'$, so by~\eqref{eq:id}
\begin{equation}\label{eq:b}
0\ge \tr\bigl(U\T(B-\rho' W)U\bigr)=\tr(U\T H U)+\delta\,\tr(U\T W U)=\gamma+\delta(w_1+\mu).
\end{equation}
Combining~\eqref{eq:a} and~\eqref{eq:b} gives $\delta(w_1+\mu)\le-\gamma\le\delta w_2$. As $\delta>0$,
\[
w_2\ge w_1+\mu>w_1 .
\]
For the numerator, using $\rho'\ge 0$ and then~\eqref{eq:b},
\[
n_2-n_1=\rho'(w_2-w_1)-\delta w_1\ \ge\ \rho'\mu-\delta w_1\ =\ b-\bigl(\gamma+\delta(w_1+\mu)\bigr)\ \ge\ b .
\]
Hence $n_2-n_1\ge b\ge 0$, and $b>0$ if $B\succ 0$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:uniq}]
Suppose $\rho_{k+1}=\rho_k$ and let $V_{k+1}$ be a maximizer. By~\eqref{eq:id} and Lemma~\ref{lem:fan}, $0=\tr(V_{k+1}\T H V_{k+1})\le c\le 0$, so $c=0$. Then $\lambda_1,\dots,\lambda_k$ are nonnegative and sum to zero, hence all vanish. The matrices $[q_1,\dots,q_k]$ and $[q_2,\dots,q_{k+1}]$ make the left-hand side of~\eqref{eq:id} vanish for $t=\rho_k$, so both are maximizers, but they span different subspaces. This contradicts uniqueness at dimension $k$. Since $\rho_{k+1}\le\rho_k$, the inequality is strict, and Theorem~\ref{thm:lt} applies.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sel}]
If $\rho_{k+1}<\rho_k$, any maximizer in $\St_{k+1}$ works by Theorem~\ref{thm:lt}. Otherwise $\rho_{k+1}=\rho_k$ and, as in the previous proof, $c=0$. Choose $x$ for $V=V_k$ by Lemma~\ref{lem:dir} and put $V_{k+1}=[V_k\ \ x]\in\St_{k+1}$. Then $\tr(V_{k+1}\T H V_{k+1})=x\T H x\ge 0$, so $V_{k+1}$ is a maximizer by~\eqref{eq:id}. The numerator increases by $x\T B x\ge 0$ and the denominator by $x\T W x>0$. Starting from any maximizer in $\St_1$ and iterating gives the sequence.
\end{proof}

\section{Examples and remarks}

\begin{example}[{\cite{fp2022}}]\label{ex:cex}
Let $W=\operatorname{diag}(10,1,1)$ and $B=2W$. Every element of every $\St_k$ is a maximizer. For $V_1=e_1$ and $V_2=[e_2\ \ e_3]$ the numerator drops from $20$ to $4$. Theorem~\ref{thm:sel} instead continues $e_1$ by a second column, for instance to $[e_1\ \ e_2]$ with numerator $22$.
\end{example}

\begin{example}\label{ex:eq}
Let $B=\operatorname{diag}(1,0)$ and $W=I_2$. Then $\rho_1=1>\rho_2=1/2$ and the numerator equals $1$ in both dimensions, so the numerator inequality in Theorem~\ref{thm:lt} need not be strict for singular $B$. For $B=\operatorname{diag}(2,1)$ and $W=I_2$ the optimal subspace is unique in both dimensions and the numerator rises from $2$ to $3$.
\end{example}

\begin{remark}
The proof of Theorem~\ref{thm:lt} gives the quantitative bounds $\tr(V_{k+1}\T W V_{k+1})\ge \tr(U\T W U)$ and $\tr(V_{k+1}\T B V_{k+1})-\tr(V_k\T B V_k)\ge x\T B x$ for the trial matrix $U=[V_k\ \ x]$, although $V_{k+1}$ need not contain $V_k$. The assumption $B\succeq 0$ enters through $b\ge 0$ and $\rho'\ge 0$.
\end{remark}

\section{Lean formalization}

The results are formalized in Lean~4 with Mathlib~\cite{mathlib2020} (v4.36.0) in the self-contained module {\small\nolinkurl{Proofs/TraceRatioMono.lean}} (906 lines), available at \url{https://github.com/wray-lee/oeis-conjectures-lean}, commit {\small\texttt{1b2563e466ed47d378c76968be59b932664c4c4d}}. The predicate \lean{TraceRatioNumeratorMonotoneConjecture} has the same body as the open proposition of that name in~\cite{fp}, and its auxiliary definitions unfold to the same terms. Table~\ref{tab:lean} lists the correspondence. The file {\small\nolinkurl{Proofs/Check/TraceRatioMono.lean}} confirms that these $12$ declarations depend only on \lean{propext}, \lean{Classical.choice}, and \lean{Quot.sound}; there is no \lean{sorry} and no \lean{native\_decide}.

\begin{table}[htbp]
\centering
\caption{Correspondence with declarations in the namespace \lean{TraceRatioMono}.}
\label{tab:lean}
{\small
\begin{tabular}{@{}ll@{}}
\toprule
Statement & Lean declaration \\
\midrule
Existence of maximizers & \lean{exists\_isTraceRatioMax} \\
$\rho_{k+1}\le\rho_k$ & \lean{traceRatio\_antitone} \\
Theorem~\ref{thm:lt} & \lean{mono\_of\_lt} \\
Theorem~\ref{thm:uniq}, strict drop & \lean{lt\_of\_unique} \\
Theorem~\ref{thm:uniq}, consequences & \lean{numerator\_mono\_of\_unique} \\
 & \lean{denominator\_strictMono\_of\_unique} \\
 & \lean{numerator\_strictMono\_of\_posDef} \\
Conjecture as stated in~\cite{fp} & \lean{traceRatioNumeratorMonotoneConjecture\_true} \\
Theorem~\ref{thm:sel} & \lean{exists\_extension}, \lean{exists\_monotone\_selection} \\
Example~\ref{ex:cex}, decrease & \lean{nonunique\_counterexample} \\
Example~\ref{ex:eq}, second instance & \lean{nonvacuity\_witness} \\
\bottomrule
\end{tabular}
}
\end{table}

Lemmas~\ref{lem:fan} and~\ref{lem:dir} correspond to the auxiliary declarations \lean{nonempty\_core}, \lean{Core.bound}, and \lean{Core.exists\_dir}. The Lean proof of the consequences of Theorem~\ref{thm:uniq} uses the eigenvector $q_{k+1}$ in place of $x$, which is legitimate under uniqueness. The first instance in Example~\ref{ex:eq} and the quantitative bounds in the remark are not stated as separate Lean theorems.

\section*{Acknowledgments}
This note and its Lean~4 formalization were generated primarily with AI systems (Claude, Gemini, and other AI models) under the supervision of Yufeng Liu, who assumes responsibility for verification and release; no human author is claimed.

\end{document}